\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\st}{\operatorname{st}}
\newcommand{\en}{\operatorname{en}}
\begin{document}
\title[The starting corner $(7,35)$ in the plane Jacobian problem]{The starting corner $(7,35)$ in the plane Jacobian problem:\\ the point $(18/7,4)$ is not a regular corner}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID: 0009-0009-1526-1178}
\date{20 November 2026}
\begin{abstract}
The note \cite{N3} excludes the standard $(2,3)$-pairs of degrees $(84,126)$ with starting
triple $((7,35),(2,0),(7,-1))$ under the additional condition that the polynomial $h$ of
degree $5$ attached to the first edge has a single root; for the only other pattern left
open by elementary arithmetic, a root of multiplicity $4$ and a simple root, that note relied
on the list of Guccione, Guccione, Horruitiner and Valqui \cite{GGV4}. We show that $(18/7,4)$ is not a
regular corner of any $(2,3)$-pair in $K[x^{\pm1/7},y]$. Hence the condition on $h$ is
automatic, and the theorem of \cite{N3} holds for every pair satisfying the other standing
data of that note. The
proof uses only the propositions of Guccione--Guccione--Valqui on regular corners, applied
to every root of the edge polynomial, together with elementary arithmetic, which is
reproduced by an ancillary script. The argument has not yet been examined by specialists.
\end{abstract}
\maketitle

\section{Statement}
Throughout, $K$ is an algebraically closed field of characteristic zero, $L^{(l)}=K[x^{\pm1/l},y]$,
$[P,Q]=P_xQ_y-P_yQ_x$ and $(m,n)=(2,3)$. We use the notation of \cite{GGV1}: $v_{\rho,\sigma}$,
$\ell_{\rho,\sigma}$, $\st_{\rho,\sigma}$, $\en_{\rho,\sigma}$; the interval of directions
$I=\,](1,-1),(1,0)]$; \emph{$(m,n)$-pairs} in $L^{(l)}$ and their \emph{regular corners}
\cite[Definitions 4.3 and 5.5]{GGV1}. For a regular corner $((a/l,b),(\rho,\sigma))$ of $(P,Q)$
we write $\ell_{\rho,\sigma}(P)=x^{k/l}p(z)$ with $z:=x^{-\sigma/\rho}y$, and we distinguish, as in
\cite[Section 5, before Remark 5.9]{GGV1}: Case I, $[\ell_{\rho,\sigma}(P),\ell_{\rho,\sigma}(Q)]\ne0$;
Case II, the bracket vanishes and $p$ has at least two distinct linear factors, the factor
$z$ included (this is how we read the condition $\#\operatorname{factors}(p)>1$ of
\cite{GGV1}); Case III, the bracket vanishes and $p=\alpha(z-\beta)^r$ with $\beta\ne0$. One always has
$v_{1,-1}(\st_{\rho,\sigma}(P))\ne0$ (loc.\ cit., by \cite[Theorem 2.6(4)]{GGV1}); Case II is called II.a) if this number is
negative and II.b) if it is positive.

\begin{theorem}\label{main}
No $(2,3)$-pair in $L^{(7)}$ has a regular corner at the point $(18/7,4)$.
\end{theorem}
\begin{corollary}\label{cor}
Let $(P,Q)$ satisfy all the conditions of \cite[Standing data 1.1]{N3} except the last one:
$(P,Q)$ is a standard $(2,3)$-pair in $L=K[x,y]$ with $[P,Q]\in K^\times$, $\deg P=84$,
$\deg Q=126$, starting triple $((7,35),(2,0),(7,-1))$ and
$(-1,1)<\operatorname{Succ}_P(1,0)<(-1,0)$, so that
$\ell_{7,-1}(P)=\lambda_P(x^2h(t))^2$ and $\ell_{7,-1}(Q)=\lambda_Q(x^2h(t))^3$ with $t=xy^7$
and $h\in K[t]$ monic of degree $5$, $h(0)\ne0$. Then $h=(t-c)^5$ with $c\in K^\times$.
Consequently, by \cite[Theorem 1.2]{N3}, there is no such pair.
\end{corollary}
\begin{remark}
If $(P,Q)$ is a $(3,2)$-pair with a regular corner, then $(Q,P)$ is a $(2,3)$-pair with the
same regular corner \cite[Proposition 4.6 and Corollary 5.7]{GGV1}; so Theorem~\ref{main} also holds for
$(3,2)$-pairs.
\end{remark}

\section{The tools}
We use the following statements, for an $(m,n)$-pair $(P,Q)$ in $L^{(l)}$ and a regular corner
$((a/l,b),(\rho,\sigma))$.
\begin{enumerate}[label=(T\arabic*),leftmargin=3em]
\item\label{T1} \cite[Proposition 5.19]{GGV1}: the point $(a/l,b)$ is the first entry of a regular
corner of Case I or of Case II of a (possibly different) $(m,n)$-pair in $L^{(l)}$; in Case I,
$l-a/b>1$; in Case II, $\gcd(a,b)>1$. The directions of these corners are not larger than
$(\rho,\sigma)$ (proof of that proposition, which uses \cite[Proposition 5.17(3)]{GGV1}).
\item\label{T2} Case I. By \cite[Proposition 1.13]{GGV1},
$v_{\rho,\sigma}(P)+v_{\rho,\sigma}(Q)=\rho+\sigma$; moreover $\en_{\rho,\sigma}(P)=m(a/l,b)$ by
definition and $\en_{\rho,\sigma}(P)=\frac mn\en_{\rho,\sigma}(Q)$ \cite[Corollary 5.7(2)]{GGV1}.
Hence
\begin{equation}\label{dirI}
m\Bigl(\frac al\rho+b\sigma\Bigr)=\frac{m}{m+n}(\rho+\sigma),
\end{equation}
which determines $(\rho,\sigma)$, and $v_{\rho,\sigma}(P)=\frac{m}{m+n}(\rho+\sigma)$,
$v_{\rho,\sigma}(Q)=\frac{n}{m+n}(\rho+\sigma)$. By \cite[Proposition 5.13]{GGV1}, either
$\frac1m\st_{\rho,\sigma}(P)=(a'/l,0)$ with $a'\in\mathbb N$ (statement and proof), or
$\{\st_{\rho,\sigma}(P),\st_{\rho,\sigma}(Q)\}=\{(k/l,0),(1-k/l,1)\}$ with $k\in\mathbb N$.
\item\label{T3} Case II. By \cite[Proposition 5.14]{GGV1}, with $d:=\gcd(a,b)$,
$\bar a:=a/d$, $\bar b:=b/d$: $d>1$, and there is $\mu\in\mathbb N$ with $d\nmid\mu$,
$\mu\le l(bl-a)+1/\bar b$, such that $(\rho,\sigma)$ is the direction orthogonal to
$(\mu\bar a-l,\ \mu\bar bl-l)$; moreover $\rho/\gcd(\rho,l)\le b$. The point
$A':=\frac1m\st_{\rho,\sigma}(P)$ lies in $\frac1l\mathbb Z\times\mathbb N_0$ (proof of that
proposition), below $(a/l,b)$ on the line of direction $(-\sigma/\rho,1)$ through it, and
$v_{1,-1}(A')\ne0$ as recalled above. One has $\ell_{\rho,\sigma}(P)=\lambda R^m$ for a
$(\rho,\sigma)$-homogeneous $R\in L^{(l)}$ \cite[Remark 3.1 and Corollary 5.7]{GGV1}.
\item\label{T4} Case II.a). $(A',\operatorname{Pred}_P(\rho,\sigma))$ is a regular corner of
$(P,Q)$ \cite[Remark 5.11]{GGV1}.
\item\label{T5} Case II, roots. Let $\lambda\in K^\times$ be a root of $p$ of multiplicity
$m_\lambda$ with
\begin{equation}\label{thr}
m_\lambda\ \ge\ \frac ml\cdot\frac{a\rho+bl\sigma}{\rho+\sigma}.
\end{equation}
Then, with $l':=\operatorname{lcm}(\rho,l)$ and $\varphi(y):=y+\lambda x^{\sigma/\rho}$, the pair
$(\varphi P,\varphi Q)$ is an $(m,n)$-pair in $L^{(l')}$ with a regular corner at
$(\frac{k}{ml},0)+\frac{m_\lambda}{m}(-\frac\sigma\rho,1)$, of direction smaller than
$(\rho,\sigma)$ \cite[Proposition 5.18]{GGV1}. Equality in \eqref{thr} cannot occur, since
this corner would lie on the diagonal, which \cite[Theorem 2.6(4)]{GGV1} forbids (proof of
that proposition).
\item\label{T6} Case II.b). Some root $\lambda\in K^\times$ of $p$ satisfies \eqref{thr}
\cite[Proposition 5.16]{GGV1}. (That the root can be taken different from $0$ uses the
hypothesis $v_{1,-1}(\st_{\rho,\sigma}(P))>0$: the multiplicity of $z$ in $p$ is then smaller
than the right-hand side of \eqref{thr}, by \cite[Remark 5.15]{GGV1}.)
\end{enumerate}

\section{Arithmetic}
In this section $(m,n)=(2,3)$. For a point $(a/l,b)$ we say that \emph{Case I is arithmetically
impossible} if, for the direction given by \eqref{dirI}, none of the starting points allowed
in \ref{T2} exists, and that \emph{Case II is arithmetically impossible below $(\rho_*,\sigma_*)$}
if no $\mu$ as in \ref{T3} gives a direction of $I$ smaller than $(\rho_*,\sigma_*)$. Put
$A:=(18/7,4)$ and
\[
C_\mu:=\bigl(\tfrac27,0\bigr)+\mu\bigl(\tfrac47,1\bigr),\qquad
D_\mu:=\bigl(\tfrac{10}7,0\bigr)+\mu\bigl(\tfrac27,1\bigr),\qquad 0\le\mu\le4 ,
\]
so that $C_4=D_4=A$, $C_1=(6/7,1)$, $C_2=(10/7,2)$, $D_2=(2,2)$, $D_3=(16/7,3)$.
\begin{lemma}\label{arith}
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]\sloppy
\item At $A=(18/7,4)$, $l=7$: Case I is arithmetically impossible (direction $(133,-83)$); the
directions allowed in Case II are $(7,-2)$ and $(7,-4)$.
\item At $C_1=(6/7,1)$, $l=7$: $l-a/b=1$ and $\gcd(6,1)=1$.
\item At $C_2=(10/7,2)$, $l=7$: Case I is arithmetically impossible (direction $(63,-43)$); the
only direction allowed in Case II below $(7,-4)$ is $(14,-9)$.
\item At $D_3=(16/7,3)$, $l=7$: Case I is arithmetically impossible (direction $(98,-73)$), and
$\gcd(16,3)=1$.
\item At $(11/14,1)$, $l=14$: Case I is arithmetically impossible (direction $(56,-41)$), and
$\gcd(11,1)=1$.
\item At $(17/7,3)$, $l=7$: Case I is arithmetically impossible (direction $(49,-39)$), and
$\gcd(17,3)=1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Direct computation, checked by the ancillary script; for instance in (a), \eqref{dirI} reads
$(\frac{18}7-\frac15)\rho+(4-\frac15)\sigma=0$, so $(\rho,\sigma)=(133,-83)$, $v(P)=20$,
$v(Q)=30$, and $\frac{133}7\cdot2a'=20$, $\frac{133}7k=30$, $\frac{133}7k=20$ have no integer
solution. For Case II in (a): $d=2$, $\bar a=9$, $\bar b=2$, and the direction attached to an
odd $\mu$ is proportional to $(7(2\mu-1),-(9\mu-7))$; here $\mu\le 7\cdot10+\frac12$. The greatest common divisor of
$7(2\mu-1)$ and $9\mu-7$ divides $35$, so $\rho/\gcd(\rho,7)\ge(2\mu-1)/5$ and the condition
$\rho/\gcd(\rho,7)\le4$ gives $\mu\le10$; the odd values $\mu=5,7,9$ give
$\rho/\gcd(\rho,7)=9,13,17$, which leaves $\mu=1$ and $\mu=3$.
\end{proof}
By \ref{T1}, \ref{T2}, \ref{T3} and Lemma~\ref{arith}:
\begin{equation}\label{dead}
\begin{minipage}{0.86\textwidth}
none of the points $C_1$, $D_3$, $(17/7,3)$ $(l=7)$ and $(11/14,1)$ $(l=14)$ is the first
entry of a regular corner of a $(2,3)$-pair in $L^{(l)}$.
\end{minipage}
\end{equation}
\begin{lemma}\label{C2}
No $(2,3)$-pair in $L^{(7)}$ has a regular corner at $C_2=(10/7,2)$ of direction smaller than
$(7,-4)$.
\end{lemma}
\begin{proof}
By \ref{T1} and Lemma~\ref{arith}(c) there would be a $(2,3)$-pair $(P',Q')$ in $L^{(7)}$ with
a regular corner $(C_2,(14,-9))$ of Case II. Put $z:=x^{9/14}y$. The point $A'$ of \ref{T3}
is $C_2-e(9/14,1)$ with $e\in\{1,2\}$ and lies in $\frac17\mathbb Z\times\mathbb N_0$, so $e=2$
and $A'=(1/7,0)$. Thus $\ell_{14,-9}(P')=x^{2/7}p(z)$ with $\deg p=4$, $p(0)\ne0$. By \ref{T3},
$\ell_{14,-9}(P')=\lambda' R^2$ with $R=x^{1/7}r(z)\in L^{(7)}$, $\deg r=2$, $r(0)\ne0$; since
$x^{1/7}z^i=x^{(2+9i)/14}y^i$ lies in $L^{(7)}$ only for $i$ even, $r$ is a multiple of $z^2-c$
with $c\ne0$, and $p=\lambda'(z^2-c)^2$. A root $\lambda$ of $z^2=c$ has $m_\lambda=2$, and the
right-hand side of \eqref{thr} is $\frac27\cdot\frac{10\cdot14-2\cdot7\cdot9}{5}=\frac45$. By
\ref{T5} some $(2,3)$-pair in $L^{(14)}$ has a regular corner at
$(\frac17,0)+(\frac9{14},1)=(11/14,1)$, which contradicts \eqref{dead}.
\end{proof}

\section{Proof of Theorem~\ref{main}}
Assume that some $(2,3)$-pair in $L^{(7)}$ has a regular corner at $A=(18/7,4)$. By \ref{T1}
and Lemma~\ref{arith}(a) there is a $(2,3)$-pair $(P,Q)$ in $L^{(7)}$ with a regular corner
$(A,(\rho,\sigma))$ of Case II, with $(\rho,\sigma)\in\{(7,-4),(7,-2)\}$. Let $A'$ be the
point of \ref{T3}. Since $\ell_{\rho,\sigma}(P)$ is a square by \ref{T3}, every root of $p$ has
even multiplicity.

\emph{The direction $(7,-4)$.} Put $z:=x^{4/7}y$. Here $A'=A-e(4/7,1)=C_{b'}$ with
$b'=4-e\in\{0,1,2,3\}$, and $\ell_{7,-4}(P)=x^{4/7}p(z)$ with $p=z^{2b'}\tilde p(z)$,
$\tilde p(0)\ne0$,
\[
\tilde p(z)=\lambda'\prod_{i}(z-c_i)^{2\mu_i},\qquad c_i\in K^\times\text{ distinct},\quad
\mu_i\ge1,\quad \sum_i\mu_i=4-b' .
\]
The right-hand side of \eqref{thr} is $\frac27\cdot\frac{18\cdot7-4\cdot7\cdot4}{3}=\frac43$, so
every root of $\tilde p$, of multiplicity $2\mu_i\ge2$, satisfies \eqref{thr}. A root with $\mu_i=4$ would force
$b'=0$ and $p=\lambda'(z-c_i)^8$, which has a single linear factor and is not Case II; so
$\mu_i\le3$. By \ref{T5}, for
every $i$ some $(2,3)$-pair in $L^{(7)}$ has a regular corner at $C_{\mu_i}$, of direction
smaller than $(7,-4)$. By \eqref{dead} and Lemma~\ref{C2}, $\mu_i\notin\{1,2\}$, so
$\mu_i=3$ for every $i$. As $\sum_i\mu_i\le4$, there is exactly one root, and $b'=1$: thus
$A'=C_1=(6/7,1)$ and $v_{1,-1}(A')<0$. We are in Case II.a) and, by \ref{T4}, $C_1$ is the
first entry of a regular corner, contrary to \eqref{dead}.

\emph{The direction $(7,-2)$.} Put $z:=x^{2/7}y$. Here $A'=A-e(2/7,1)=D_{b'}$ with
$b'=4-e\in\{0,1,2,3\}$, and $\ell_{7,-2}(P)=x^{20/7}p(z)$ with $p=z^{2b'}\tilde p(z)$,
$\tilde p(0)\ne0$, $\deg\tilde p=2(4-b')$. The case $b'=2$ is excluded by $v_{1,-1}(A')\ne0$,
since $D_2=(2,2)$. If $b'=3$, then $A'=D_3$ and $v_{1,-1}(A')<0$: we are in Case II.a) and
$D_3$ is the first entry of a regular corner by \ref{T4}, contrary to \eqref{dead}. Let
$b'\in\{0,1\}$. Then $v_{1,-1}(A')>0$, we are in Case II.b), and the right-hand side of
\eqref{thr} is $\frac27\cdot\frac{18\cdot7-4\cdot7\cdot2}{5}=4$. By \ref{T6} some root
$\lambda\ne0$ of $p$ has multiplicity $2\mu\ge4$, with $\mu\le4-b'$, and by \ref{T5} some
$(2,3)$-pair in $L^{(7)}$ has a regular corner at $D_\mu$. The value $\mu=2$ is the case of
equality in \eqref{thr}, which cannot occur. The value $\mu=3$ contradicts \eqref{dead}. The
value $\mu=4$ requires $b'=0$ and $p=\lambda'(z-\lambda)^8$, which has a single linear factor
and is not Case II. \qed

\section{Proof of Corollary~\ref{cor}}
By the definition of the starting triple \cite[Definition 6.2]{GGV1}, $((7,35),(7,-1))$ is a
regular corner of the $(2,3)$-pair $(P,Q)$ in $L^{(1)}$, with $\frac12\st_{7,-1}(P)=(2,0)$; so
$\ell_{7,-1}(P)=x^4p(z)$ with $z=x^{1/7}y$ and $p(z)=\lambda_Ph(z^7)^2$. The bracket of
$\ell_{7,-1}(P)$ and $\ell_{7,-1}(Q)$ vanishes, both being powers of $x^2h(t)$ up to constants
\cite[(D1)]{N3}; $p$ has at least seven distinct roots, and
$v_{1,-1}(2,0)>0$: we are in Case II.b). A root $c$ of $h$ of multiplicity $k$ gives seven
roots of $p$ of multiplicity $2k$. The right-hand side of \eqref{thr} is
$2\cdot\frac{7\cdot7-35}{6}=\frac{14}3$, so by \ref{T6} some root of $h$ has multiplicity
$k\ge3$, and by \ref{T5} some $(2,3)$-pair in $L^{(7)}$ has a regular corner at
$(2,0)+k(\frac17,1)$. For $k=3$ this point is $(17/7,3)$, contrary to \eqref{dead}; for $k=4$
it is $(18/7,4)$, contrary to Theorem~\ref{main}. Hence $k=5$ and $h=(t-c)^5$. The last
assertion is then \cite[Theorem 1.2]{N3}, since $(P,Q)$ now satisfies all its standing data. \qed

\section{Scope}
\begin{itemize}[leftmargin=2em]
\item \textbf{Proved here, relative to the cited results:} Theorem~\ref{main} and
Corollary~\ref{cor}. The inputs are \ref{T1}--\ref{T6}, that is
\cite[Theorem 2.6(4), Remark 2.8, Definitions 4.3, 5.5, Propositions 1.13, 4.6, 5.13, 5.14, 5.16, 5.17(3), 5.18, 5.19,
Corollary 5.7, Remarks 3.1, 5.11, and the discussion of the cases before Remark 5.9]{GGV1},
and, for the corollary, \cite[Definition 6.2]{GGV1} and the theorem of
\cite{N3}, which itself rests on the results listed in the scope section of that note and on
an exact computation.
\item \textbf{Verified by exact computation:} Lemma~\ref{arith} and the numerical values in
the proofs (ancillary file \texttt{verify\_7\_35.py} in the folder \texttt{anc}; Python
standard library only).
\item \textbf{Not claimed:} a statement on the plane Jacobian conjecture itself; a new bound
on the degree of a counterexample; a statement on the pairs with starting corner $(7,35)$
and another starting triple.
\item The argument has been checked only by the author with AI assistance (Claude,
Anthropic); it has not been validated by professionals.
\end{itemize}

\end{document}